\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!60!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\TT}{\mathbb T}
\newcommand{\OO}{\mathcal O_R}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\DeclareMathOperator{\dist}{dist}
\title{Nonlinear orbital stability at a degenerate spectral threshold in a coupled Klein--Gordon system}
\author{Atsuo Sadahiro}
\date{7 December 2026 --- Preprint version 1.0.0}
\begin{document}
\maketitle
\begin{abstract}
We study a pure rotating relative equilibrium of a two-component complex Klein--Gordon system with the phase-sensitive potential $\operatorname{Re}(az_1^3z_2^2)$ on a fixed cubic torus of dimension at most three. At the upper transverse spectral threshold the homogeneous transverse linearization has a zero Jordan chain. Nevertheless, nonlinear orbital stability in energy space holds exactly when $0<|a|R^3<3m$, where $R$ is the background amplitude and $m$ the first mass-squared coefficient. Stability follows from fourth-order coercivity of a conserved energy--charge functional, including perturbations with nearby charges. At and above the nonlinear threshold, an exact fixed-charge Routh reduction and a momentum estimate yield homogeneous unstable trajectories. Every sufficiently close homogeneous exact-charge datum of negative relative energy escapes a fixed small orbital tube in both time directions, with total confinement time bounded in terms of its energy deficit. For a specified family of perturbations of size $\varepsilon$, the first exit time from a fixed small orbital neighborhood has order $\varepsilon^{-2}$ at equality and $\varepsilon^{-1}$ above it. We also prove strict-region stability and exact-charge nonlinear instability when an admitted lattice mode has a positive exponent. The latter family has first exit time $\gamma^{-1}\log(1/\varepsilon)+O(1)$, where $\gamma$ is the maximal lattice growth exponent. These conclusions concern the stated local field equation, with no microscopic derivation or infinite-volume assertion.
\end{abstract}
\noindent\textbf{Keywords:} coupled Klein--Gordon equations; orbital stability; degenerate coercivity; Routh reduction; exit times.

\section{Introduction}
The stability of rotating or standing waves is often studied through conserved energy and charges. In the degenerate case the quadratic form can fail to control nonsymmetry directions, so that a spectral test or a strictly positive second variation does not settle nonlinear stability. Maeda \cite{maeda} develops criteria for degenerate Hamiltonian bound states; Garrisi \cite{garrisi} treats energy minimization under two charge constraints for coupled Klein--Gordon equations. In mechanical systems, Routh reduction gives magnetic Lagrangians at fixed momentum \cite{routh}; instability criteria for degenerate equilibria with gyroscopic forces have also been studied \cite{celletti}. We do not claim novelty for these techniques.

Here a resonant polynomial coupling leaves one weighted phase symmetry. We compute the higher-order constrained energy of a pure rotating state at a particular spectral edge, and establish both nonlinear alternatives directly. This gives a model-specific sharp threshold with a nonsemisimple zero eigenvalue on either side of the nonlinear transition. A dynamical escape proof, rather than a negative potential test alone, is essential on the unstable side. The distinct quartic and sextic effective potentials give different exit-time orders. The same equation admits a separate exponential instability mechanism at actual lattice wave numbers. The results are local in state space and for fixed model parameters and box size.

\section{Equation, solution class and statements}
Fix $n\in\{1,2,3\}$, $L,c,m,m_2,R>0$ and $a\in\CC\setminus\{0\}$. Use the cubic torus $\TT_L^n=(\RR/L\mathbb Z)^n$ with normalized measure and the equation
\begin{equation}\label{eq:pde}
 z_{tt}-c^2\Delta z+\operatorname{diag}(m,m_2)z+
 \overline{\nabla_{\rm hol}P(z)}=0,
 \qquad P(z)=az_1^3z_2^2.
\end{equation}
The force is the real gradient of $\operatorname{Re}P$ under the real Euclidean inner product on $\CC^2$. A constant rotation of $z_2$ lets us assume $a=A=|a|$. Set
\[
 \omega=\sqrt m,\quad W=\operatorname{diag}(1,-3/2),\quad
 w=9/4,\quad b=3\omega/2,\quad h=2AR^3.
\]
The symmetry $z\mapsto e^{iW\theta}z$ preserves $P$, and $z(t)=Re^{i\omega t}e_1$ is a solution. Its phase-space orbit is
\[
 \OO=\{(Re^{i\theta}e_1,i\omega Re^{i\theta}e_1):\theta\in\RR\}.
\]
Write $D(t)=\dist_{H^1\times L^2}((z,z_t)(t),\OO)$. Energy solutions are taken in $C_tH^1\cap C_t^1L^2\cap L^4_{\rm loc,t}L^{12}_x$. Orbital stability refers to all sufficiently close initial states in energy space, with global solutions remaining arbitrarily close for forward time. Our stable conclusions hold in both time directions. The conserved quantities are
\begin{align}
 E(z,v)&=\frac12\int (|v|^2+c^2|\nabla z|^2+m|z_1|^2+m_2|z_2|^2)+\operatorname{Re}\int P(z),\label{eq:E}\\
 J(z,v)&=\operatorname{Im}\int z^*Wv.\label{eq:J}
\end{align}
Their background values are $E_0=mR^2$, $J_0=\omega R^2$.

\begin{theorem}[Upper edge]\label{th:A}
Assume $m_2=b^2+h$. The orbit $\OO$ is nonlinearly orbitally stable if and only if $AR^3<3m$. In this case, every sufficiently close energy datum has a global solution with $D(t)\le C D(0)^{1/2}$ for all $t\in\RR$, without restricting $J$ to $J_0$. If $AR^3\ge3m$, there are homogeneous exact-charge data with $D(0)\asymp\varepsilon$ whose first forward exit time $T_\varepsilon$ from a fixed sufficiently small orbital tube satisfies
\[
 T_\varepsilon\asymp
 \begin{cases}\varepsilon^{-2},&AR^3=3m,\\ \varepsilon^{-1},&AR^3>3m.\end{cases}
\]
More generally, on the unstable part of this edge, fix a sufficiently small tube of radius $\rho>0$. For every sufficiently close homogeneous datum with $J=J_0$ and $e=E_0-E>0$, the first exits in the positive and negative time directions exist, with positive elapsed times $T_+,T_-$. Writing $\ell=2$ if $AR^3>3m$ and $\ell=3$ at equality, one has
\begin{equation}\label{eq:negativeenergy}
 T_+,T_-\ge c D(0)^{1-\ell},\qquad T_++T_-\le C e^{-(\ell-1)/(2\ell)}.
\end{equation}
In particular the specified family above has the stated orders in both time directions. Throughout this edge the homogeneous transverse linear block has a zero eigenvalue of algebraic multiplicity two and geometric multiplicity one. Constants in the assertions are for fixed parameters (and fixed exit radius).
\end{theorem}
\begin{theorem}[Strict upper region]\label{th:B}
If $m_2>b^2+h$, all sufficiently close energy data have global solutions satisfying $D(t)\le C D(0)$ for all $t\in\RR$.
\end{theorem}
\begin{theorem}[Open lattice band]\label{th:C}
Suppose an admitted lattice vector $k\in (2\pi/L)\mathbb Z^n$ satisfies
\begin{equation}\label{eq:band}
 |m_2+c^2|k|^2-b^2|<h.
\end{equation}
Let $\gamma>0$ be the maximum positive real transverse exponent over the lattice. There are trigonometric-polynomial initial data with $J=J_0$ and energy distance comparable to $\varepsilon$ (also $O(\varepsilon)$ in $H^2\times H^1$) whose solutions reach a fixed small positive orbital distance. For this family and a fixed sufficiently small exit radius, their first exit time satisfies $T_\varepsilon=\gamma^{-1}\log(1/\varepsilon)+O(1)$.
\end{theorem}

\begin{lemma}[Local theory and conservation]\label{lem:local}
Equation \eqref{eq:pde} is locally well posed in the stated energy solution class, with lifespan bounded below in terms of the energy-space norm and fixed parameters. Both \eqref{eq:E} and \eqref{eq:J} are conserved.
\end{lemma}
\begin{proof}
For $n=3$, the continuous torus wave estimate at the admissible pair $(4,12)$, with $H^1\times L^2$ initial data and $L^1_tL^2_x$ forcing, follows from \cite[Corollary 2.8]{ruff}, after scaling the box and wave speed. We use only the continuous estimate. Together with the energy estimate it controls the norm $X_T=\norm{z}_{C H^1}+\norm{z_t}_{C L^2}+\norm{z}_{L^4 L^{12}}$ (viewed as the norm of the solution). The quartic force is bounded in $L^1L^2$ by $CT^{1/2}\norm{z}_{C H^1}^2\norm{z}_{L^4L^{12}}^2$: two factors are placed in $L^\infty L^6$ and two in $L^4L^{12}$. Writing $Q(z)=\overline{\nabla_{\rm hol}P(z)}$, telescoping the four factors gives, on a ball of radius $K$ in the solution norm,
\[
 \norm{Q(z)-Q(\widetilde z)}_{L^1L^2}
 \le CT^{1/2}K^3\norm{z-\widetilde z}_{X_T}.
\]
The difference factor can be placed in one of the $L^\infty L^6$ slots; the other factors have the same bounds as above. The mass term contributes $CT$. On intervals $T\le1$ we can use a common linear estimate constant. Given an energy-norm bound $M_0$ on the initial data, choose a solution ball with $K=2C_0(M_0+1)$, where $C_0\ge1$ is a common linear estimate constant. Choose $T>0$ so that the Duhamel map sends the ball to itself and $C(T+T^{1/2}K^3)<1/2$, increasing $C$ if necessary. This yields existence and uniqueness by contraction, with uniqueness on larger intervals by subdivision. If the energy norm stays bounded by $M_0$, the same positive restart time works at every time in the existence interval, proving continuation in either direction. For $n<3$ extend as fields independent of extra coordinates on a cubic three-torus; translation invariance and uniqueness preserve this subspace.

For smooth solutions, the real chain rule gives energy conservation by periodic integration by parts. Charge conservation follows from the weighted identity $\sum_j W_{jj}z_j\partial_jP=0$, periodic integration by parts and the diagonal real mass matrix. For general energy data use the real orthogonal Fourier projection onto $|k_j|\le N(2\pi/L)$, projecting both the data and the nonlinear force. The finite-dimensional equations preserve $E,J$ exactly because the projection is self-adjoint and $v,Wz$ lie in its range. Uniform Duhamel contraction estimates (the projection is a contraction on $L^2$), convergence of the data, and dominated convergence of the projected force in $L^1L^2$ give convergence in the local solution norm. Energy and charge are continuous in $H^1\times L^2$, since $H^1\hookrightarrow L^5$ for the potential. Taking limits proves conservation, and restarting gives conservation throughout the interval of existence.
\end{proof}

\section{Spectrum and strict-region results}\label{sec:strict}
Set $z=e^{i\omega Wt}(Re_1+u)$. In these variables the equation is autonomous, with linear gyroscopic term $2i\omega Wu_t$ and shifted mass $M-\omega^2W^2$. The transverse linear equation is real-linear. In a real Laplacian eigenbasis, with eigenvalue $\mu=|k|^2$ and $q=m_2+c^2\mu$, its block on the real and imaginary transverse coordinates is
\begin{equation}\label{eq:block}
 Y_{tt}+2b\begin{pmatrix}0&1\\-1&0\end{pmatrix}Y_t+
 \operatorname{diag}(q-b^2+h,q-b^2-h)Y=0.
\end{equation}
The characteristic polynomial and squared roots are
\begin{align}
 p_q(\lambda)&=\lambda^4+2(q+b^2)\lambda^2+(q-b^2)^2-h^2,\label{eq:char}\\
 \lambda^2&=-(q+b^2)\pm\sqrt{4qb^2+h^2}.
\end{align}
Because $q,b,h>0$, the lower squared root is strictly negative and the roots in $\lambda^2$ are distinct. The upper squared root is positive precisely in \eqref{eq:band}; outside the closed band all four eigenvalues are distinct imaginary. At either edge there is a double zero with one-dimensional kernel by the rank-one stiffness. In particular at the upper edge for $\mu=0$ there is a length-two zero Jordan chain, while all $\mu>0$ are individually bounded. This last fact is a statement about individual linear modes, not nonlinear stability. The longitudinal linearization is the rotating free massive wave.

\subsection{Proof of Theorem \ref{th:B}}
Write $v=z_t$, $v_0=v-i\omega Wz$, $j=J-J_0$, and define the conserved functional $F=E-E_0-\omega j+\kappa j^2$ with any fixed $\kappa>0$. Completing the square gives
\begin{equation}\label{eq:Fstrict}
 F=\tfrac12\norm{v_0}_2^2+\tfrac{c^2}{2}\norm{\nabla z}_2^2+\tfrac{m_2-b^2}{2}\norm{z_2}_2^2+\operatorname{Re}\int P(z)+\kappa j^2.
\end{equation}
Rotate the mean of $z_1$ to a positive real $r$ and write $z_1=r+\xi$, $\int\xi=0$. Near $\OO$, $r$ is near $R$. The quadratic transverse potential is $(m_2-b^2)|z_2|^2/2+Ar^3\operatorname{Re}(z_2^2)$, uniformly positive for $r$ close to $R$ under the strict inequality. The remaining integrated polynomial terms have degree at least three in $(\xi,z_2)$, and by $H^1\hookrightarrow L^p$ for $p\le5$ are bounded by $C(B^3+B^4+B^5)$, $B=\norm{\xi}_{H^1}+\norm{z_2}_{H^1}$. Poincar\'e and absorption yield $F\ge c_1(\norm{v_0}_2^2+B^2+j^2)$. The charge identity
\[
 j=\omega(r^2-R^2)+\omega\norm{\xi}_2^2+\omega w\norm{z_2}_2^2+\operatorname{Im}\int z^*Wv_0
\]
controls $|r-R|$ by $C(|j|+B^2+\norm{v_0}_2)$. Thus locally $D^2\le C F$. Conversely $F\le C'D^2$ by its $C^2$ regularity and vanishing first derivative on the compact orbit (also directly from \eqref{eq:Fstrict}). Conservation excludes first exit from a sufficiently small fixed tube, and Lemma \ref{lem:local} gives continuation and the asserted bound in both time directions.

\subsection{Proof of Theorem \ref{th:C}}
Use the rotating equation on the real Hilbert space $X=H^2\times H^1$. Its first-order form is $\dot U=\mathcal L U+N(U)$, where $U=(u,u_t)$ and $N$ contains only terms of degrees two through four in $u$ in the velocity component. The algebra property of $H^2$ for $n\le3$ gives $\norm{N(U)}_X\le C\norm{U}_X^2$ on a small fixed ball, with local Lipschitz continuity.

We first prove a uniform linear estimate $\norm{S(t)}_{X\to X}\le M_0e^{\gamma t}$, $t\ge0$. For all sufficiently large $q$, the positive conserved mode energy of \eqref{eq:block}, namely $(|Y_t|^2+Y^TK_qY)/2$ with $K_q=\operatorname{diag}(q-b^2+h,q-b^2-h)$, is uniformly equivalent to $|Y_t|^2+(1+\mu)|Y|^2$. Conservation follows by skew symmetry of the gyroscopic matrix. Multiplying by $1+\mu$ and summing controls the high-mode $X$ norm with uniform constants. The longitudinal part is uniformly bounded via its free massive wave energy and the invertible rotating velocity transformation. The remaining transverse modes are finite in number. The positive exponents occur only in this finite set, with diagonalizable blocks there, and the edge blocks grow at most linearly, hence are bounded by $C_\gamma e^{\gamma t}$. The other blocks are bounded. This proves the estimate and supplies the strongly continuous linear group by Fourier construction (also locally for negative times). The Duhamel contraction in $X$ yields local solutions and continuation for bounded $X$ norm. These are energy solutions by the embedding $H^2\hookrightarrow L^\infty$.

Choose a real eigenvector $V=(v,\gamma v)$ supported in a single transverse mode attaining $\gamma$, normalized by $\norm{V}_X=1$, and write $\beta_0=\norm{v}_{H^1}>0$. With $U(0)=\varepsilon V+O_X(\varepsilon^2)$, the Duhamel estimate under the bootstrap $\norm{U(t)}_X\le 2\varepsilon e^{\gamma t}$ is
\begin{equation}\label{eq:bootstrap}
 \norm{U(t)-\varepsilon e^{\gamma t}V}_X
 \le M_0C_0\varepsilon^2e^{\gamma t}
  +\frac{4M_0C}{\gamma}\varepsilon^2e^{\gamma t}(e^{\gamma t}-1)
 \le C_1\varepsilon^2e^{2\gamma t}.
\end{equation}
For a sufficiently small fixed $\delta>0$ this strictly improves the bootstrap up to $t_*=\gamma^{-1}\log(\delta/\varepsilon)$ and proves existence to that time by continuation. There $D(t_*)\ge\norm{u_2(t_*)}_{H^1}\ge\beta_0\delta-C_1\delta^2\ge\beta_0\delta/2$. For the exact charge condition take initial rotating position $(r_\varepsilon,\varepsilon v_2)$ and rotating velocity $(0,\varepsilon\gamma v_2)$ with $r_\varepsilon=(R^2-w\varepsilon^2\norm{v_2}_2^2)^{1/2}$. In rotating variables $J=\omega\int (Re_1+u)^*W^2(Re_1+u)+\operatorname{Im}\int (Re_1+u)^*Wu_t$. The imaginary term vanishes at these data; the first term equals $J_0$ exactly. The longitudinal position correction is $O(\varepsilon^2)$ by rationalizing the square root. Initial distance is comparable to $\varepsilon$ because the transverse position is nonzero and of that order.

Fix $0<\rho<\beta_0\delta/2$ independent of $\varepsilon$. The first exit time $T_\varepsilon$ at $D=\rho$ is at most $t_*$. The rotating-to-laboratory norm equivalence, comparison to the unperturbed rotating orbit state and the bootstrap imply $D(t)\le C_2\varepsilon e^{\gamma t}$ for $0\le t\le t_*$. At first exit this yields $T_\varepsilon\ge\gamma^{-1}\log(\rho/(C_2\varepsilon))$. The two bounds prove the logarithmic law for this family. Neither monotonic growth nor a universal exit law for all data is used.

\section{Upper-edge stability}\label{sec:stable}
Assume $m_2=b^2+h$. For $I=\int|Wz|^2$ and $v_J=v-iJWz/I$, orthogonal velocity splitting in the real inner product gives
\begin{equation}\label{eq:B}
 B(z)=\frac{m(I-R^2)^2}{2I}+\frac{c^2}{2}\norm{\nabla z}_2^2+\frac h2\norm{z_2}_2^2+\operatorname{Re}\int P(z).
\end{equation}
In fact $E-E_0=\norm{v_J}_2^2/2+B+(J^2-J_0^2)/(2I)$, since $M=mW^2+\operatorname{diag}(0,h)$ and $J_0^2=mR^4$. Here and below $I>0$ near the orbit.

Rotate the mean of $z_1$ to a positive $r$, and set $z_1=r+\xi$, $z_2=p+is+\eta$, with $p,s\in\RR$ and $\xi,\eta$ mean zero. The residual phase sign on $z_2$ does not affect the estimates. Use $H=(\xi,p,\eta)$ with product $H^1\times\RR\times H^1$ norm. At $H=0$ all first derivatives in $H$ vanish for each fixed $r,s$ near $R,0$: the mean-zero variations integrate to zero, and the homogeneous $p$ derivative vanishes by evenness. At $(r,s,H)=(R,0,0)$ the quadratic part in $H$ is
\[
 \frac{c^2}{2}(\norm{\nabla\xi}_2^2+\norm{\nabla\eta}_2^2)+h\norm{p+\operatorname{Re}\eta}_2^2.
\]
In the product Hilbert norm $\norm H^2=\norm{\xi}_{H^1}^2+p^2+\norm{\eta}_{H^1}^2$, the displayed quadratic part is at least $\mu_H\norm H^2$, with
\[
 \mu_H=\min\left\{h,\frac{c^2}{2[1+(L/(2\pi))^2]}\right\}>0.
\]
Indeed the mean-zero constraints eliminate the cross term between $p$ and $\operatorname{Re}\eta$, and Poincar\'e gives $\norm{\xi}_2\le (L/(2\pi))\norm{\nabla\xi}_2$ and the analogous estimate for $\eta$. The integrated quintic is a continuous polynomial on $H^1$ by $H^1\hookrightarrow L^5$, so the hard Hessian varies continuously in operator norm. Taylor expansion along hard variables therefore gives
\begin{equation}\label{eq:hard}
 B\ge f(u,y)+c_H\norm{H}^2,\qquad
 y=s^2,\quad u=r^2+wy-R^2,
\end{equation}
where
\[
 f(u,y)=\frac{m u^2}{2(R^2+u)}+A\big[R^3-(R^2+u-wy)^{3/2}\big]y.
\]
This is analytic in a real neighborhood of $(0,0)$. Its Taylor expansion through degree three is
\begin{align}
 f(u,y)={}&\frac{m}{2R^2}(u-\alpha y)^2+C_4y^2
 -\frac{m u^3}{2R^4}-\frac{3A}{8R}(u-wy)^2y
 +O((|u|+|y|)^4),\label{eq:expansion}\\
 \alpha={}&\frac{3AR^3}{2m},\qquad C_4=\frac{9AR(3m-AR^3)}{8m}.
\end{align}
If $AR^3<3m$ then the quadratic form in $(u,y)$ is positive definite, yielding $f\ge c(u^2+s^4)$ locally. In particular no pointwise closeness assumption is needed for the nonzero spatial modes.

To accommodate nearby charges, put $j=J-J_0$ and choose a sufficiently large fixed $\kappa>0$. The same functional as above satisfies
\[
 F=\tfrac12\norm{v_J}_2^2+B+j(J_0/I-\omega)+(\kappa+1/(2I))j^2.
\]
The exact identity $I-R^2=u+\norm{\xi}_2^2+w(p^2+\norm{\eta}_2^2)$ shows that $|J_0/I-\omega|\le C(|u|+\norm{H}^2)$. Young's inequality and a small tube give
\begin{equation}\label{eq:coerc}
 F\ge c_3(\norm{v_J}_2^2+u^2+s^4+\norm{H}^2+j^2).
\end{equation}
In these coordinates $|r-R|\le C(|u|+s^2)$. The velocity is reconstructed as $v_J+iJWz/I$, so comparison to the aligned orbit state bounds $D$ by $C(|u|+|s|+\norm{H}+|j|+\norm{v_J}_2)$. Thus $D^4\le C F$ locally. The functional $F$ is $C^2$, vanishes on $\OO$, and has vanishing first derivative there by the square completion \eqref{eq:Fstrict} (which is also valid at the edge). Consequently $F\le C' D^2$ locally. Conservation excludes a first exit when $D(0)$ is sufficiently small, proves $D(t)\le C D(0)^{1/2}$, and gives global continuation in both directions by Lemma \ref{lem:local}.

\section{Upper-edge instability and escape}\label{sec:escape}
Restrict to homogeneous data and a local phase chart $z=e^{iW\theta}(r,p+is)$, $r>0$. Let $q=(r,p,s)$ and
\[
 I=r^2+w(p^2+s^2),\qquad \beta=-\tfrac32(p\,ds-s\,dp),\qquad
 V(q)=\tfrac12(mr^2+m_2(p^2+s^2))+Ar^3(p^2-s^2).
\]
The homogeneous kinetic energy is $(|\dot q|^2+2\dot\theta\,\beta(\dot q)+I\dot\theta^2)/2$ and $J=I\dot\theta+\beta(\dot q)$. Subtracting $J\dot\theta$ from the Lagrangian and eliminating $\dot\theta$ at fixed $J$ yields the Routhian
\begin{equation}\label{eq:routh}
 \mathcal L_J=\tfrac12G(\dot q,\dot q)+\mathcal M(\dot q)-V_J(q),
 \quad G=\mathrm{Id}-\beta\otimes\beta/I,\quad \mathcal M=J\beta/I,\quad V_J=V+J^2/(2I).
\end{equation}
Indeed the chain-rule contribution from the substitution cancels because the phase momentum equals $J$. The metric is positive because $|\beta(\dot q)|^2\le w(p^2+s^2)|\dot q|^2<I|\dot q|^2$. The phase is recovered by $\dot\theta=(J-\beta(\dot q))/I$. This construction is local on the smooth covering chart: the residual sign identifies $(p,s)$ with $(-p,-s)$ and leaves the orbital distance invariant. No freeness of the symmetry at the pure state is assumed.

At $J=J_0$, $V_{J_0}-E_0=B$ with $B$ restricted to homogeneous positions. Its Hessian in the hard variables $(r,p)$ at $(R,0,0)$ is $\operatorname{diag}(4m,2h)$. The implicit function theorem applied to $\partial_u f=0$ gives $u=U(y)=\alpha y+O(y^2)$. On the minimizing valley $p=0$, $r=r_*(s)=(R^2+U(s^2)-ws^2)^{1/2}$, both hard derivatives vanish. Define $H=(r-r_*(s),p)$ and $X=(s,H)$. On a sufficiently small chart the potential is
\begin{equation}\label{eq:valley}
 B=V_{\mathrm{eff}}(s)+D_h(s,H),\quad
 D_h\asymp |H|^2,\quad |\partial_sD_h|\le C|H|^2,
\end{equation}
by integral Taylor expansion in $H$ and bounded third derivatives. Here $V_{\mathrm{eff}}(s)=f(U(s^2),s^2)$. If $AR^3>3m$, then $C_4<0$ and $V_{\mathrm{eff}}(s)=C_4s^4+O(s^6)$. At equality, $\alpha=9/2$ and the cubic term in \eqref{eq:expansion} at $u=\alpha y$ is $-6561m y^3/(128R^4)$. Substituting $U(y)$ changes the completed square only at degree four and the cubic term only at degree four or higher. Hence
\begin{equation}\label{eq:neg}
 V_{\mathrm{eff}}(s)=-Ks^{2\ell}+O(s^{2\ell+2}),\quad
 V_{\mathrm{eff}}'(s)=-2\ell Ks^{2\ell-1}+O(s^{2\ell+1}),
\end{equation}
with $K>0$, $\ell=2$ above threshold, $\ell=3$ at equality. The derivative estimate uses analyticity.

\subsection{A direct momentum estimate with the magnetic term retained}
Use $G,\mathcal M$ also for the pullbacks to $X$. Subtract the exact differential of
\[
 \psi(s,H)=\int_0^s\mathcal M_s(t,0)\,dt+\sum_j H_j\mathcal M_{H_j}(s,0)
\]
from $\mathcal M$. In this chart, writing $I_*(s)=r_*(s)^2+ws^2$, the function is explicitly $\psi=3J_0ps/(2I_*(s))$. Consequently
\[
 \widetilde{\mathcal M}_s=-\frac{3J_0p}{2}
 \left(\frac1I+\frac1{I_*}-\frac{sI_*'}{I_*^2}\right)
 =-3\omega p+O\bigl(|p|(|s|+|H|)\bigr).
\]
The other components are $\widetilde{\mathcal M}_{r-r_*}=0$ and $\widetilde{\mathcal M}_p=(3J_0s/2)(I^{-1}-I_*^{-1})$. The resulting one-form $\widetilde{\mathcal M}$ and its $s$ derivative vanish on $H=0$, so both are $O(|H|)$ uniformly. The nonzero leading term in $\widetilde{\mathcal M}_s$ shows that the magnetic force has not been discarded: its curvature is unchanged by subtracting $d\psi$. Take any homogeneous exact-charge datum in the small tube with conserved relative energy $-e<0$. While the state stays in that tube, positivity of the metric and \eqref{eq:valley} imply
\begin{equation}\label{eq:energybound}
 e+c_4(|H|^2+|\dot X|^2)\le -V_{\mathrm{eff}}(s)\le C_4' |s|^{2\ell}.
\end{equation}
The soft coordinate cannot vanish. By the residual sign symmetry and a continuous lift of the phase chart we may take $s>0$ throughout the connected confinement interval containing the initial time. Then $s\ge c_5 e^{1/(2\ell)}$ and $|H|+|\dot X|\le C s^\ell$.

The canonical momentum $p_s=\sum_j G_{sj}\dot X_j+\widetilde{\mathcal M}_s$ satisfies $|p_s|\le C s^\ell$. Its Euler--Lagrange equation gives
\[
 \dot p_s=\tfrac12(\partial_sG)(\dot X,\dot X)
 +(\partial_s\widetilde{\mathcal M})(\dot X)-V_{\mathrm{eff}}'(s)-\partial_s D_h.
\]
The first, second and fourth terms on the right are $O(s^{2\ell})$, while the negative derivative in \eqref{eq:neg} is positive of order $s^{2\ell-1}$. Shrinking the fixed tube gives $\dot p_s\ge c_6 s^{2\ell-1}$, hence
\[
 \dot p_s\ge c_7\max\{e^{(2\ell-1)/(2\ell)},|p_s|^{(2\ell-1)/\ell}\}.
\]
In particular no sign restriction on the initial momentum is needed. Integrating on any subinterval of confinement, its length is at most
\begin{align*}
 C\int_{-\infty}^\infty\frac{dp}{\max\{e^{(2\ell-1)/(2\ell)},|p|^{(2\ell-1)/\ell}\}}
 &=2C\Big(1+\frac{\ell}{\ell-1}\Big)e^{-(\ell-1)/(2\ell)}.
\end{align*}
The integral is evaluated by splitting at $|p|=e^{1/2}$. This bounds the length of the entire connected confinement interval, in both time directions, even for an initially negative momentum. No time reversibility is invoked. The estimate includes the magnetic force, not an appeal to a converse potential criterion.

\subsection{First orbital exit and its lower bound}
On the homogeneous fixed-charge tube $D\asymp |s|+|H|+|\dot X|$. For the upper bound compare with the phase-aligned state, using smooth phase-velocity reconstruction. For the lower bound the amplitude $r$, the transverse coordinates and the reduced velocities are smooth local functions of the phase-aligned phase-space state, vanishing in the relevant deviations on the orbit. Aligning the phase of $z_1$ is uniformly Lipschitz near a compact orbit, up to the residual sign; all norms used in this comparison are invariant under that sign. Normalized torus measure identifies the energy norm of constant states with the Euclidean norm. For negative-relative-energy data \eqref{eq:energybound} then gives $D\asymp s$ throughout confinement. Fix a sufficiently small $\rho>0$ so that $D\le\rho$ implies chart validity and the estimates above. As long as the solution is confined, $r$ stays away from zero, the phase velocity is bounded, and smooth ODE continuation is possible; hence both finite endpoints of the connected confinement interval are first exits with $D=\rho$. The preceding integral proves the upper estimate in \eqref{eq:negativeenergy}. The homogeneous ODE solution is a PDE solution by uniqueness.

At either first exit, \eqref{eq:energybound} and the distance comparison imply $\rho\le C(s+s^\ell)$ there, so the endpoint soft coordinate is at least some $\sigma>0$ independent of the datum. On the entire interval $|\dot s|\le C s^\ell$ yields
\[
 \left|\frac{d}{dt}s^{1-\ell}\right|\le(\ell-1)C,
 \qquad T_\pm\ge\frac{s(0)^{1-\ell}-\sigma^{1-\ell}}{(\ell-1)C}.
\]
Since $s(0)\asymp D(0)$, this proves the lower estimates in \eqref{eq:negativeenergy} for sufficiently small $D(0)$. No monotonicity of $s$ is assumed.

For the particular family choose $s(0)=\varepsilon>0$, $H(0)=0$, $\dot X(0)=0$, with phase velocity determined by $J_0$. Its energy deficit is $e=-V_{\mathrm{eff}}(\varepsilon)\asymp\varepsilon^{2\ell}$ and $D(0)\asymp\varepsilon$. Equation \eqref{eq:negativeenergy} gives matching exit-time orders in both directions. This proves Theorem \ref{th:A}. For arbitrary negative-relative-energy data the energy deficit need not be comparable to $D(0)^{2\ell}$; we do not assert the matching order for every such datum.

\section{Discussion and limitations}
At the upper edge the quadratic part of the full action $E-\omega J$ is
\[
 \tfrac12\norm{\delta v-i\omega W\delta z}_2^2
 +\tfrac{c^2}{2}\norm{\nabla\delta z}_2^2+h\norm{\operatorname{Re}\delta z_2}_2^2.
\]
It is nonnegative and has real kernel dimension three: $\delta z_1$ constant complex, $\delta z_2$ constant purely imaginary, and $\delta v=i\omega W\delta z$. Thus it is not the one-negative-direction, symmetry-only-kernel setting of Assumptions 2--3 in Section 2 of Maeda \cite{maeda}. This comparison is limited to those hypotheses, not a claim of novelty relative to all degenerate stability criteria. Routh reduction and the broader converse Lagrange--Dirichlet problem are classical. Our negative-relative-energy conclusion is a form of total instability (cf. Palamodov \cite{palamodov}), restricted to the homogeneous fixed-charge reduction. It gives a quantitative residence-time bound without assuming small magnetic curvature. In fact, at $(r,p,s)=(R,0,0)$,
\[
 d\mathcal M=-3\omega\,dp\wedge ds,\qquad
 \iota_{\partial_s}d\mathcal M=3\omega\,dp\ne0.
\]
Celletti and Negrini \cite[Section 2, H1 and Theorem 2.1]{celletti} assume an even-dimensional soft subspace with an invertible skew form on it; our reduced potential has a one-dimensional Hessian kernel, on which every skew form is zero. In the January 2008 technical-report version of Freire, Garcia and Tal \cite[Section 6, Theorem 3]{freirereport}, the gyroscopic extension requires vanishing force coefficients in the soft direction for the orders considered here. That condition does not hold in our valley chart; the nonzero contraction with the Hessian kernel is invariant under a smooth coordinate change and is not removed by a gauge. The journal abstract \cite{freire} confirms the gyroscopic extension, but its full final text was not available for theorem-level comparison. Burgos \cite{burgos} studies total instability for electromagnetic Lagrangians under a weak-magnetism hypothesis. In arXiv:2506.19135v1, Section 1.1 (Theorem 1.1 and Proposition 1.2), the condition is $d-l/2\ge1$, with $d,l$ the first nonzero jet degrees of the magnetic one-form and potential, respectively. The alternative condition before Proposition 1.3 is $d-l_1/2>\min\{l_2-l_1,m_{\rm met}\}$, where $m_{\rm met}$ is the first nonconstant metric degree. Here the potential starts quadratically ($l=l_1=2$) and the nonzero magnetic curvature forces a linear term in any gauge with zero constant term ($d=1$). Thus neither condition holds. The positive hard quadratic part must be included when determining $l$; the higher-order effective potential along the valley is not the full potential.

Nonzero gyroscopic forces in degenerate systems are also studied by Bolotin and Negrini \cite{bolotin}. Their accessible abstract concerns nondegenerate gyroscopic forces, whereas our reduced curvature has rank two in three configuration dimensions. This does not exclude applicability of their individual results to a subspace or a further reduction. The complete theorem hypotheses of that paper and some other closely related work on strong gyroscopic coupling have not been verified. These comparisons concern stated sufficient hypotheses, not an exhaustive exclusion of all earlier theorems or a priority claim. Our proof uses a single soft direction and the hard-variable energy control to estimate the derivative of a gauged canonical momentum; it does not assert existence of an asymptotic orbit at zero relative energy.

The open-band test uses the actual lattice. It does not imply instability on a finite box missing the band, and a continuum dispersion relation alone cannot settle that question. At or below the lower edge, in the absence of an admitted growing mode, no nonlinear classification is made here. Theorems \ref{th:A}--\ref{th:C} do not establish uniformity as $L\to\infty$, rates for arbitrary perturbations, escape of all inhomogeneous negative-relative-energy data, asymptotic convergence, or the nonlinear stability of any mixed rotating branch. The potential and field equation are postulated; no derivation from a microscopic theory or claim of physical realization is made. The v0.2.0 statements and proofs received an independent internal AI audit (IA01), which reported support within their stated scope, not external expert peer review. The present revision clarifies the exposition and literature comparison without changing the three theorem statements or their scope. Numerical simulation is not used.

\paragraph{Review and reproducibility.} This preprint was prepared with primarily AI-generated text. The human author accepts responsibility for the scientific claims, limitations and references, and reports understanding part of the proofs. The v0.2.0 manuscript received an independent internal AI audit; no external expert peer review has been performed. Novelty relative to the full literature remains unconfirmed. No specific funding was received and the author declares no conflicts of interest. The manuscript is licensed under CC BY 4.0 (\url{https://creativecommons.org/licenses/by/4.0/}). A separate algebraic companion, \texttt{REL-P2-companion-v1.0.0.zip}, has been prepared under the MIT License for separate release. With Python 3 and SymPy 1.14.0, run \texttt{python verify.py} after extraction. Its 133 finite assertions (including overlapping checks) support specific identities and examples; they do not mechanize the analytic proofs or establish novelty. No public repository identifier is asserted at this stage.

\end{document}